\documentclass{amsart}
\usepackage{amssymb,amsmath,microtype}

\newtheorem{Theo}{Theorem}
\newtheorem{Lem}[Theo]{Lemma}

\DeclareMathOperator{\Comm}{Comm}
\DeclareMathOperator{\SAut}{SAut}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\m}{\mathfrak m}
\newcommand{\ab}{\mathrm{ab}}

\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Compactly generated simple envelopes of free pro-p groups},
  pdfauthor={Yiftach Barnea, Sean B. Lynch, Jan-Christoph Schlage-Puchta, Matteo Vannacci}
}

\begin{document}

\title[Compactly generated simple envelopes of free pro-\(p\) groups]%
  {Compactly generated simple envelopes\\ of free pro-\(p\) groups}

\author[Y. Barnea]{Yiftach Barnea}
\address[Y. Barnea]{Department of Mathematics,\newline
  \hspace*{\parindent}Royal Holloway, University of London, Egham, United Kingdom}

\author[S. B. Lynch]{Sean B. Lynch}
\address[S. B. Lynch]{School of Science\newline
  \hspace*{\parindent}Westlake University, Hangzhou, China}

\author[J. C. Schlage-Puchta]{Jan-Christoph Schlage-Puchta}
\address[J. C. Schlage-Puchta]{Institut f\"ur Mathematik,\newline
  \hspace*{\parindent}Universit\"at Rostock, Rostock, Germany}

\author[M. Vannacci]{Matteo Vannacci}
\address[M. Vannacci]{Dipartimento di Matematica e Informatica ``Ulisse Dini'',\newline
  \hspace*{\parindent}Universit\`a degli Studi di Firenze, Firenze, Italy}

\maketitle

\begin{Theo}\label{thm:main}
For every prime \(p\), every non-abelian free pro-\(p\) group of finite rank
is isomorphic to a compact open subgroup of a compactly generated,
abstractly simple, totally disconnected locally compact group.
\end{Theo}

We use the construction of Barnea, Ershov, Le Boudec, Reid, Vannacci and
Weigel~\cite[Section~11]{BELRVW}. Let \(P\) be a non-abelian free pro-\(p\)
group of finite rank \(d\) and \(F\) the abstract free subgroup generated
by a free basis of \(P\). The group \(L_1(P)\) is the subgroup of
\(\Comm(P)\) generated by \(P\), embedded by inner automorphisms, and the
images of \(\SAut(U\cap F)\) for all open subgroups \(U\le P\) of index at
most \(p\). Here \(\SAut\) denotes the automorphisms of determinant \(1\)
on the abstract abelianization. Each such automorphism extends to \(U\),
which is the pro-\(p\) completion of \(U\cap F\) by
\cite[Lemma~2.17(1)]{BELRVW}.

Write \(K_1(P)\) for the normal core of \(P\) in \(L_1(P)\).
The group \(L_1(P)\) is compactly generated and contains \(P\) as a compact open
subgroup. For \((d,p)\ne(2,2)\), Corollaries~11.6 and~11.10
of~\cite{BELRVW} give the following properties.
\begin{itemize}
  \item If \(K_1(P)=1\), then \(L_1(P)\) is abstractly simple.
  \item The subgroup \(K_1(P)\) is contained in every open \(U\le P\) of
  index at most \(p\) and is invariant under the extensions of
  \(\SAut(U\cap F)\) for all such \(U\).
\end{itemize}

\section{Comparing the abelianizations of two kernels}

Suppose \(P\) has free basis \(a,b,y_1,\ldots,y_e\), with \(e\ge2\), and
write \(K=K_1(P)\). Let \(A=\overline{\langle a,b\rangle}\) and let \(C\)
be the kernel of the retraction \(r:P\to A\) sending each \(y_j\) to \(1\).
Let \(\chi:P\to(\Fp,+)\) send \(y_1\) to \(1\) and every other basis
element to \(0\). Set \(U=\ker\chi\) and \(D=C\cap U\). Since \(K\le U\),
the subgroup \(N=K\cap C\) equals \(K\cap D\). It is closed, because \(K\)
is the intersection of conjugates of the compact subgroup \(P\), and it
is normalized by \(A\).

Put \(\Lambda=\Zp[[A]]\), the completed group algebra. Abelianizations
below are topological. The group \(C^{\ab}\) is a free left
\(\Lambda\)-module on the classes of the \(y_j\), with \(A\) acting by
conjugation. Likewise, \(D^{\ab}\) is a free left \(\Lambda\)-module on the
kernel letters of a free basis of \(U\) consisting of \(a,b\) and letters
in \(D\), including \(y_2\). Indeed, take the Schreier basis of \(U\cap F\)
from \(1,y_1,\ldots,y_1^{p-1}\). Keep \(a,b\) and, for \(i>0\) and
\(g\in\{a,b\}\), replace \(y_1^i g y_1^{-i}\) by
\(y_1^i g y_1^{-i}g^{-1}\). This is a Nielsen basis change, and every
letter other than \(a,b\) in the resulting basis lies in \(D\).
The number of kernel letters for \(U\) is \(s=p(d-1)-1\ge2\).

For the module assertion, let \(H\) be either \(P\) or \(U\) and let \(E\)
be the kernel of its retraction onto \(A\). If its free basis is
\(a,b,z_1,\ldots,z_t\), with \(z_i\in E\), then \(E\) is the closed normal
closure of the \(z_i\). Conjugation on \(E^{\ab}\) factors through \(A\)
and gives the continuous action of \(\Lambda\), by taking the inverse
limit over the finite \(A\)-invariant quotients induced by open normal
subgroups of \(H\). The classes of the \(z_i\) generate \(E^{\ab}\) as a
compact \(\Lambda\)-module, giving a surjection \(\Lambda^t\to E^{\ab}\).
The group \(\Lambda^t\rtimes A\) is pro-\(p\), as seen by reducing modulo
\(p^n\) and passing to finite quotients of \(A\). The homomorphism
\(H\to\Lambda^t\rtimes A\) sending the \(z_i\) to the standard vectors and
acting as the identity on \(A\) induces a left inverse
\(E^{\ab}\to\Lambda^t\).

In each of \(C^{\ab}\) and \(D^{\ab}\), the image of \(N\) is closed and is
a left \(\Lambda\)-submodule, since \(N\) is compact and normalized by
\(A\). The automorphisms \(z_i\mapsto z_i z_j\) for \(i\ne j\), fixing the
other basis elements, belong to the relevant discrete \(\SAut\) and
preserve the retraction. Thus they preserve \(N\) in each ambient
group, using \(N=K\cap C=K\cap D\). On the module they add the \(i\)-th
coordinate to the \(j\)-th. Subtracting the original vector from its
transform isolates the \(i\)-th coefficient in slot \(j\). Using the
reverse addition isolates it in slot \(i\) as well. This shows that the
submodule is a direct sum of copies of a single closed left ideal.
For \(c\in\langle a,b\rangle\), the automorphism \(z_i\mapsto c z_i c^{-1}\)
also belongs to the relevant discrete \(\SAut\) and preserves the
retraction. It acts on the \(i\)-th coefficient by right multiplication
by \(c\). By density of \(\mathbb Z[\langle a,b\rangle]\) in \(\Lambda\)
and closedness, the ideal is two-sided. Write \(I^{\oplus e}\) and
\(J^{\oplus s}\) for the resulting images of \(N\) in
\(C^{\ab}\) and \(D^{\ab}\), respectively.

Let \(f:D^{\ab}\to C^{\ab}\) be the \(\Lambda\)-linear map induced by
inclusion. Then \(f(J^{\oplus s})=I^{\oplus e}\), since both images come
from \(N\). Every coordinate of \(f(J^{\oplus s})\) belongs to \(J\) by
two-sidedness. Also, the basis vector for \(y_2\) in \(D^{\ab}\) maps to
the basis vector for \(y_2\) in \(C^{\ab}\). Projecting onto the
\(y_2\)-coordinate gives \(I=J\).

Let \(\m=\ker(\Lambda\to\Fp)\) be the mod-\(p\) augmentation ideal.
The \(y_1\)-coordinate of the image of \(f\) lies in \(\m\). Indeed,
the homomorphism \(C\to(\Fp,+)\) with kernel \(D\) factors through the
mod-\(p\) augmentation of that coordinate. Projecting
\(f(J^{\oplus s})=I^{\oplus e}\) onto the \(y_1\)-coordinate gives
\[
 I\subseteq J\m=I\m.
\]
Consequently \(I\subseteq\bigcap_{n\ge1}\m^n=0\). For the last equality,
the image of \(\m\) in each finite group-ring quotient
\((\mathbb Z/p^m\mathbb Z)[A/B]\), for \(B\) open normal in \(A\), is
nilpotent. Over \(\Fp\), the augmentation ideal of a finite \(p\)-group
is nilpotent by induction on the group order. A central element \(z\)
of order \(p\) gives the nilpotent ideal \((z-1)\), and quotienting by
that ideal gives the group algebra of the quotient by \(\langle z\rangle\).
Nilpotence then lifts modulo \(p^m\).

Thus \(N\) has trivial image in \(C^{\ab}\). For \(u\in K\), the element
\(uy_2u^{-1}y_2^{-1}\) lies in \(K\cap C=N\), and its class in
\(C^{\ab}\) is \((r(u)-1)[y_2]\). Here conjugation by \(u\) on
\(C^{\ab}\) is the action of \(r(u)\). Since \([y_2]\) is a basis element
and \(A\) embeds in \(\Lambda^\times\), we have \(r(u)=1\).
The Nielsen moves \(y_j\mapsto y_j w_j\), where \(w_j\) is an abstract
word in \(a,b\), belong to \(\SAut(F)\) and preserve \(K\).
Composing them with \(r\) shows that every continuous homomorphism
\(P\to A\) fixing \(a,b\) and sending each \(y_j\) to an abstract word in
\(a,b\) kills \(K\).

\section{Separation by substitutions into two generators}

\begin{Lem}\label{lem:separation}
Let \(P\) be free pro-\(p\) on \(a,b,y_1,\ldots,y_e\), with \(e\ge1\),
and let \(A=\overline{\langle a,b\rangle}\).
The intersection of the kernels of the continuous homomorphisms \(P\to A\)
that fix \(a,b\) and send each \(y_j\) to an abstract word in \(a,b\)
is trivial.
\end{Lem}

\begin{proof}
Use the Magnus representation into the group of formal series with
constant coefficient \(1\) in the noncommuting variables
\(X,Z,Y_1,\ldots,Y_e\) over \(\Fp\). This group is pro-\(p\) by truncation
in total degree. Send \(a,b,y_j\) to \(1+X,1+Z,1+Y_j\), respectively.
The representation is faithful. In any finite \(p\)-group quotient
\(Q\) of \(P\), substitute each variable by the corresponding generator
image minus \(1\) in \(\Fp[Q]\). The nilpotence of the augmentation ideal
makes the substitution well defined and recovers the image in \(Q\).

For \(g\ne1\), take the nonzero Magnus series for \(g-1\).
Let \(k\) be the fewest \(Y\)-letters in any of its nonzero monomials,
and \(\ell\) the fewest \(X,Z\)-letters among monomials with exactly
\(k\) \(Y\)-letters. Choose \(h>\ell\) with \(h\ge2\), and set
\[
 M=h+e+2,\qquad W_j=X^h Z^j X Z^{e-j+1}\quad(1\le j\le e).
\]
We construct words \(w_j\) in \(a,b\) whose Magnus displacements
\(w_j-1\) start in degree \(M\) and have lexicographically least monomial
\(W_j\) in that degree, with coefficient \(1\). The order on the
alphabet is \(X<Z\). Use the convention \([u,v]=u^{-1}v^{-1}uv\).
If the initial homogeneous forms of \(u-1\) and \(v-1\) are \(S\) and
\(T\), the homogeneous term of degree \(\deg S+\deg T\) in \([u,v]-1\)
is \(ST-TS\), and there are no lower-degree terms.
Let \(c_j=[a,b,\ldots,b]\) be left-normed with \(j\) copies of \(b\).
Its least initial monomial is \(XZ^j\), with coefficient \(1\), by
successively bracketing with \(b\) on the right. Bracket \(c_j\) with
\(a\) on the left \(h-1\) times to obtain \(d_j\), whose least initial
monomial is \(X^hZ^j\). Then \(w_j=[d_j,c_{e-j+1}]\) has the claimed
initial monomial, since \(X^h Z^j\) starts with a longer run of \(X\)'s
than \(XZ^{e-j+1}\).

Substitute \(Y_j\mapsto w_j-1\), leaving \(X,Z\) fixed. Since \(M>\ell\),
the terms in degree \(kM+\ell\) of the result can come only from the
monomials having \(k\) \(Y\)-letters and \(\ell\) \(X,Z\)-letters, using
the degree-\(M\) parts of the displacements. Among those monomials the
replacements \(Y_j\mapsto W_j\) give distinct words. To see this, in a
replaced word each maximal run of at least \(h\) consecutive \(X\)'s ends with
the initial \(X^h\) of a block \(W_j\). There are only \(\ell<h\) letters
outside the blocks, and each block has a single isolated \(X\) after its
initial run and ends with \(Z\). Reading the length-\(M\) block starting
at the last \(h\) letters of each such run recovers the inserted letters
\(Y_j\). The remaining letters are the original \(X,Z\)-letters.

In the expansion of a given monomial, replacing each \(Y_j\) by \(W_j\)
gives the least word in degree \(kM+\ell\). Choosing any larger term of
the same degree at the first differing substitution increases the
word lexicographically. The least of these distinct words therefore
has nonzero coefficient in the substituted series. This is the Magnus
series of the image of \(g\) minus \(1\) for the homomorphism sending
\(y_j\) to \(w_j\), so that homomorphism detects \(g\).
\end{proof}

By Lemma~\ref{lem:separation}, \(K_1(P)=1\) for every \(d\ge4\).
The required group in these ranks~is~\(L_1(P)\).

\section{Ranks two and three}

Suppose \(P\) has rank \(d\in\{2,3\}\). For a chosen free basis of \(P\),
let \(P_1,P_2\) be the kernels of the first and second basis exponent maps
to \(\mathbb Z/p^2\mathbb Z\). They are open and together generate \(P\).
Indeed, their join contains every basis element and is closed because
it contains the open subgroup \(P_1\). By the pro-\(p\) Schreier formula,
each \(P_i\) has rank \(1+p^2(d-1)\ge4\).

Identify \(\Comm(P_i)\) with \(\Comm(P)\) using the common system of open
subgroups up to restriction. In \(\Comm(P)\), form
\[
 G=\langle L_1(P_1),L_1(P_2)\rangle.
\]
This group is open and compactly generated, and it contains \(P\) as a
compact open subgroup. If \(R\) is a nontrivial abstract normal subgroup
of \(G\), then \(R\cap P_i\ne1\) for each \(i\) by
\cite[Lemma~2.13(2)]{BELRVW} applied in \(\Comm(P_i)\). Here the
normalizer of \(R\) is open because it contains \(G\), and a
non-abelian free pro-\(p\) group of finite rank has trivial quasi-center.
Since \(R\cap L_1(P_i)\) is normal in \(L_1(P_i)\), abstract simplicity
of \(L_1(P_i)\) implies \(L_1(P_i)\le R\) for each \(i\).
Hence \(R=G\), completing the proof~of~Theorem~\ref{thm:main}.

\end{document}